\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathrm A}
\newcommand{\C}{\mathrm C}
\newcommand{\dt}{\operatorname{det}}

\newcommand{\code}[1]{\texttt{#1}}
\title{Cascading Giant Transients and Permanent Drift Separation\\in Lorentz-Covariant Event Ants}
\author{T. daesaka}
\date{30 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We classify the entire evolution of an exceptional resonant two-ant family in a classical collinear Lorentz-covariant event model. For every integral boost parameter $c=2\cosh\alpha\ge3$ and every nonnegative integral offset $z$, take the resonance $r=36$ and separation $k=M_{12}+zM_{36}$, where $M_j=\sinh(j\alpha)/\sinh\alpha$. One ant executes exactly $K(c)$ complete giant macro-intervals of length $36(1+C_6)$, with $C_j=2\cosh(j\alpha)$ and $K$ an explicit monic polynomial of degree 28. A single delayed ray then destroys this candidate macrohistory. Four further read corrections lead to permanent least read periods 36 for both ants, with distinct displacement vectors $M_{36}U_{-105}$ and $M_{36}U_{-35}$, where $U_j=(\cosh(j\alpha),\sinh(j\alpha))$. The number of reads in the complete macro-intervals scales as $36c^{34}$, whereas the subsequent delay to the second ant's final scattering, measured in its own reads from the last completed macro-interval, scales as $288c^{54}$. We establish these conclusions by an exact computer-assisted proof: congruence selection, finite polynomial identities and sign certificates, Diophantine ray intersections, integer lattice-point counts over double-index histories, and eight exact integer base cases. The certificates treat unbounded offsets and infinite final tails, not merely long simulations. The two large scales are transient counts rather than periods of the full spacetime memory.
\end{abstract}

\section{Introduction}
Langton's ant is a deterministic walker coupled to a binary memory on a spatial lattice \cite{langton,gajardo}. The event model considered here replaces spatial memory with persistent directed signals emitted at spacetime events. It is a classical deterministic rule; its covariant construction should not be confused with a quantum walk or a fixed spatial grid invariant under arbitrary boosts. Earlier manuscripts \cite{resonance,odd,even} develop arithmetic resonances in this model. In particular, the odd resonant family $r=3m$ has a permanent giant least read period for one ant, and the usual even family ($m\ge8$, $m\ne12$) has a common low drift and least read period $r$. The value $m=12$ is exceptional: an additional low-drift intersection creates a long repeated macrohistory. The previous even-family analysis did not settle its actual first departure or its ultimate dynamics.

This paper resolves that exceptional family. The key difficulty is not finding the first few intersections, but excluding all other intersections over an enormous, double-indexed history, and then over both infinite final tails. A macroscopic repeat of the read word does not justify iterating it forever: the age of a persistent signal source and the changing relative separation must be tracked. Indeed, a source in a much earlier macro-interval changes the companion ant before the anticipated terminal supply disappears; an even longer second transient follows.

Our main theorem specifies an entire candidate path, certifies its causal consistency, and therefore establishes that it is the actual path. All indices and positions are exact. The unbounded parameter range is established by polynomial identities and certified inequalities on a half-line, with finitely many smaller boosts handled by exact integer arithmetic. This is a computer-assisted proof, not a claim that these finite checks have been independently formalized or that the behavior of all possible event-ant initial conditions is known.

\section{Model and arithmetic coordinates}
Let $\alpha>0$, with $c=2\cosh\alpha\in\Z$, $c\ge3$. In physical $(t,x)$ coordinates write
\[
 U_j=(\cosh(j\alpha),\sinh(j\alpha)),\qquad
 M_j=\frac{\sinh(j\alpha)}{\sinh\alpha},\qquad C_j=2\cosh(j\alpha).
\]
In the exact coordinates $(2t,x/\sinh\alpha)$ the vector $U_j$ is represented by $(C_j,M_j)$; we use the same notation in these coordinates, and determinants below always use this exact representation. Both sequences obey
\[
 X_{j+1}=cX_j-X_{j-1},\quad
 (M_0,M_1)=(0,1),\quad (C_0,C_1)=(2,c).
\]
For negative indices $M_{-j}=-M_j$ and $C_{-j}=C_j$. The step $U_j$ has physical proper time one and is future timelike. Define
\[
 \Gamma=\{(y_0,y_1)\in\Z^2:y_0\equiv cy_1\pmod 2\}.
\]
The vectors $U_0=(2,0)$ and $U_1=(c,1)$ form a basis of $\Gamma$. The recurrences imply that any adjacent $U_j,U_{j+1}$ form a basis. In particular every $U_j$ is primitive, and
\begin{equation}
 \dt(U_j,U_l)=2M_{l-j}.\label{eq:det}
\end{equation}
Thus a difference of two lattice points parallel to $U_j$ is an integer multiple of $U_j$.

\begin{definition}[Two-ant rule]
At a read event $(X,g)$, $g$ is an integral frame index and the bit $b\in\{0,1\}$ is the parity of the previously emitted signals which reach $X$. A signal from $(Y,f)$ reaches $X$ if
\[
 X-Y=hU_{f+37}\quad\text{for some }h\in\Z_{>0}.
\]
The current event emits a persistent ray along $U_{g+37}$ regardless of $b$, and the next event is
\begin{equation}
 g'=g+2-72b,\qquad X'=X+U_{g'}.\label{eq:rule}
\end{equation}
The initial events are $(X_\A,g_\A)=(0,0)$ and
$(X_\C,g_\C)=(kU_{37},72)$ with $k=M_{12}+zM_{36}$. There are no prior signals.
\end{definition}
The arithmetic restriction on $c$ is imposed for our proof and chosen resonance. The geometric rule is expressed in terms of relative frame boosts, steps and ray directions, not absolute observer coordinates; a common Lorentz transformation changes their coordinate representation, not the intersection relation. The initial data are fixed in the displayed reference frame.

Every future hop is timelike. In particular an emitter cannot affect another read at the same physical time. The time increase between successive reads of one ant is at least one in physical units, so only finitely many reads precede a finite time. This gives causal uniqueness by induction over read times (simultaneous reads can be processed together). Consequently a proposed collection of paths with correct starting states, successive steps and all read parities is the actual trajectory. This observation applies to infinite compressed paths: one need not enumerate their reads to establish uniqueness.

A \emph{least read period} is the least positive period of the eventual binary word of an individual ant, indexed by that ant's read number. It need not be a period of the entire memory, the instantaneous two-ant state, or the sequence of globally interleaved reads.

\section{Classification theorem and the two transient scales}
In the following formulas let
\begin{align}
 L&=C_6=c^6-6c^4+9c^2-2, & P_*&=36(1+L),\\
 K(c)&=c^{28}-28c^{26}+349c^{24}-2552c^{22}+12146c^{20}\notag\\
 &\quad-39464c^{18}+89315c^{16}-141104c^{14}+153573c^{12}\notag\\
 &\quad-111676c^{10}+51284c^8-13408c^6+1614c^4-56c^2-2.\label{eq:k}
\end{align}
\begin{theorem}[Complete exceptional family]\label{thm:main}
For every integer $c\ge3$ and every integer $z\ge0$, the two-ant rule above has the following evolution, up to a common translation and the $z$ prepended cycles of A.
\begin{enumerate}
\item After the initial scattering described in Section~\ref{sec:base}, C reaches an additional black read $T$ in frame zero. Its next $K(c)$ complete macro-intervals each have $P_*$ reads, with the word
\[
 0^{36}(10^{35})^{L-1}10^{34}1.
\]
The last of these reads is a black terminal event. The corresponding displacement is $G=M_{36}(U_{-35}+LU_{-33})$.
\item Before the next candidate terminal, a C ray from completed macro-index
$i=K-(8c^4-31c^2+2)$ and zero-based high-block index
$u=(c^2-1)(c^2-4)$, emitted in frame $-48$, first changes A's expected white read in frame $-24$ to black. Call this event $F_0$.
\item The only subsequent corrections relative to the current simple candidate cycles are $F_1,F_2,F_3,F_4$ in Table~\ref{tab:corrections}; their exact positions are given in Section~\ref{sec:post}. After $F_4$ both ants follow their terminal cycles forever. Each has least read period 36; their displacements per 36 reads are respectively $M_{36}U_{-105}$ and $M_{36}U_{-35}$.
\end{enumerate}
The number of C reads in the complete macro-intervals is exactly $KP_*$.
Let $T_C=T+KG$. For $c\ge5$, the read count of C after $T_C$ through $F_3$ is $36(1+b_3)$, where $b_3$ is a polynomial of degree 54, with leading coefficient 8, specified by a determinant quotient below. In particular
\begin{equation}
 KP_*=36c^{34}(1+O(c^{-2})),\qquad
 36(1+b_3)=288c^{54}(1+O(c^{-2})).\label{eq:scales}
\end{equation}
The cases $c=3,4$ have the same corrections and final cycles, with exact integer indices in place of the generic $a_2,b_3$ polynomials.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{ccrrl}
\toprule
Event & Ant & Frame & Expected $\to$ actual & Effect\\
\midrule
$F_0$ & A & $-24$ & $0\to1$ & first departure from macrohistory\\
$F_1$ & A & $-24$ & $1\to0$ & intermediate high drift\\
$F_2$ & A & $-72$ & $0\to1$ & relayed scattering\\
$F_3$ & C & $0$ & $0\to1$ & C final low drift\\
$F_4$ & A & $-72$ & $1\to0$ & A final high drift\\
\bottomrule
\end{tabular}
\caption{Corrections beginning with the first departure. These comparisons are against the current simple continuation, not a single fixed reference bit sequence. Physical event times occur in the listed order.}
\label{tab:corrections}
\end{table}

The two counts in \eqref{eq:scales} are successive intervals of the \emph{same} ant C, not periods or simultaneous elapsed times. The A read-index difference between $F_0$ and $F_4$ is instead $36a_2+48\sim684c^{18}$. The highly unequal read counts are compatible with the very different rapidities. The exact counts for representative boosts illustrate the first scale:
\begin{center}
\begin{tabular}{rrr}
\toprule
$c$ & $K(c)$ & $P_*$\\
\midrule
3 & $494483819128$ & $11628$\\
4 & $10287225779800702$ & $97308$\\
5 & $11267823721230569848$ & $435564$\\
6 & $2723091300150707568382$ & $1411308$\\
12 & $1354296405086097129257675034238$ & $103063068$\\
\bottomrule
\end{tabular}
\end{center}
Even at $c=3$ the first count is $5{,}749{,}857{,}848{,}820{,}384$. This motivates the compressed proof rather than direct iteration.

\section{Proof framework: families and modular selection}\label{sec:families}
A family of read events is described by an ant label, a position $X+nD$, frame $g$, inclusive integer range $l\le n\le u$ (allowing $u=\infty$), and prescribed bit $b$. For a singleton, use $D=0$ and $l=u=0$. The emitter ray has direction $V=U_{g+37}$. A double-index family contains $X+nD+iG$; the second index enumerates repetitions. Families below are disjoint as read-number sets of their respective ants. Their chronological connections are checked using \eqref{eq:rule}, with periodic connections verified by equal drifts.

Put $P_j^{(s)}=M_jU_{j+1+s}$ and $P_j=P_j^{(0)}$. The identity
\begin{equation}
 P_{j+1}^{(s)}-P_j^{(s)}=U_{2j+2+s}
\label{eq:p}
\end{equation}
follows by summing the hyperbolic arithmetic progression, and holds for negative $j$ as well. The baseline positions are congruent, modulo $M_{36}\Gamma$, to $B_{\mathrm{ant}}+P_j$, where $B_\A=0$, $B_\C=M_{12}U_{37}$ and $j=g/2\pmod{36}$. Every drift is in $M_{36}\Gamma$. The emission direction is likewise congruent to $U_{2j+37}$. We check these stronger lattice divisibilities, not just coordinatewise divisibility.

An arrival requires the determinant of the receiver--sender difference with the emission direction to vanish. The representative determinant divided by $2$ must therefore be zero modulo $M_{36}$. The following finite phase rule is certified for $c\ge4$ (the exact smaller cases do not depend on this symbolic cutoff):
\begin{center}
\begin{tabular}{ll}
\toprule
Source and receiver & permitted (source phase, receiver phase)\\
\midrule
same ant & $(j,j)$ for $0\le j<36$\\
A to C & $(0,0), (24,0), (24,12), (18,18)$\\
C to A & $(0,0), (12,0), (12,24), (18,18)$\\
\bottomrule
\end{tabular}
\end{center}
Here a phase is $g/2\bmod36$, not the physical boost index. To certify the table, evaluate
\[
 f=\tfrac12\dt(B_R+P_a-B_S-P_j,U_{2j+37})
\]
for the $4\cdot36^2=5184$ representatives as polynomials in $c$. For allowed pairs $f$ is divisible by $M_{36}$; for other pairs the certified remainder satisfies $0<f-M_{36}\lfloor f/M_{36}\rfloor<M_{36}$. The floor certificates are described in Section~\ref{sec:arithmetic}. Thus excluding other pairs is valid uniformly in the indices and parameters. For allowed pairs exact determinant division by $2M_{36}$ is valid. Phase selection is only a necessary condition; all surviving pairs must still be checked.

\section{Initial scattering and offset reduction}\label{sec:base}
We first fix $z=0$, set $k_0=M_{12}$, and define
\begin{align}
 D_0&=M_{36}U_{37},\quad D_H=M_{36}U_{39},\quad D_L=M_{36}U_3,\\
 s&=M_{24}/c,\quad Q=M_{22}/c+C_{36},\\
 N&=(M_{60}-M_{48}-M_{12})/M_{10},\\
 B_A&=sD_H+M_{36}U_1,\quad B_C=k_0U_{37}+QD_0+M_{36}U_1,\\
 T&=B_C+ND_L.\label{eq:T}
\end{align}
Integrality, nonempty domains and all boundary connections are certified. The pre-macro candidate is listed in Appendix~\ref{app:base}. In this candidate A's tail is temporarily allowed to continue forever. C's candidate ends at $T$, a black event with old frame zero. Note that checking an unbounded A tail in isolation from later C events does not yet prove its actual permanence.

The baseline audit has 256 ordinary read families. It tests each against all 256 ordinary emission families and the 36 additional offset families defined below (74,752 pairs). All nonzero ordinary intersections supply exactly one arrival at every event of the indicated receiving family. The complete list is
\begin{center}
\begin{tabular}{ll@{\qquad}ll}
\toprule
Receiver & Source & Receiver & Source\\
\midrule
AS36 & AS0, CO12 & AH1 & AS1\\
CO0 & AS0 & AHdblack & COdwhite\\
COdblack & AL18 & AT$-17$ & AL$-17$\\
CT$-17$ & CL$-17$ & T & AL$-12$\\
\bottomrule
\end{tabular}
\end{center}
AS36 receives two rays and is white. Every listed other receiver is black, the unlisted families white. The 36 additional families have no arrivals. Along with the successive-step identities, this certifies the initial candidate in the absence of its later macrohistory, subject to the external-ray checks below.

\paragraph{Unbounded offsets.}
Before the second ant starts, A has its isolated cycle: from the origin white, the next 35 reads are white and the frame-72 event at $D_0$ is black, supplied by the origin's ray. In successive cycles, only the corresponding phase-zero black receives that persistent origin ray; all other rays are excluded by same-phase congruence and the fact that their direction is not parallel to $D_0$. The same-phase representative test applies to these isolated families; at $c=3$ its 1,296 same-ant representatives can also be checked directly by the two integer recurrences. For $z>0$, the event at $zD_0$ has frame 72 and bit one, hence the same successor as the base origin of frame zero and bit zero. C starts later and its translated initial position is $k_0U_{37}$. The origin stationary ray of the base case is replaced by the actual emission from $-zD_0$ after translation; on future events its set of hits is identical, with hop index increased by $zM_{36}$. The actual shifted-origin read is already fixed by the isolated trajectory. All other early emissions are contained in the infinite overcover
\begin{align}
 E_0&:\ -\ell D_0,\quad \ell\ge0,\quad V=U_{109},\\
 E_j&:\ P_j-\ell D_0,\quad 1\le j<36,\ \ell\ge1,\quad V=U_{2j+37}.
\end{align}
The audits eliminate all arrivals from this overcover, including to the macrohistory and final tails; the extra possible emissions at negative indices need not actually have occurred. Thus the translated future geometry is the same for all $z$. The $z=0$ ray at the initial origin and the prehistory origin ray for $z>0$ are treated as a single stationary source in the corresponding reference candidate. This is not a finite offset test.

\section{Exact macrohistory and its first departure}\label{sec:first}
Set
\[
 D'_0=M_{36}U_{-35},\quad D'_H=M_{36}U_{-33},\quad
 G=D'_0+LD'_H.
\]
The proposed C trajectory after $T$ comprises 73 families per macro-interval indexed by $i\ge0$. Their positions, frames and bits are
\begin{center}
\small
\begin{tabular}{lllll}
\toprule
Family & position & index & frame & black iff\\
\midrule
M0L$j$ & $T+iG+P_j^{(-72)}$ & $j=1,\ldots,36$ & $2j-72$ & never\\
M0H$j$ & $T+iG+P_j^{(-72)}+aD'_H$ & $1\le a\le L$ & $2$ if $j=1$ & $j=1$\\
 & & ($a\le L-1$ if $j=36$) & else $2j-72$ & \\
M0T & $T+(i+1)G$ & singleton & 0 & always\\
\bottomrule
\end{tabular}
\end{center}
A macro-interval excludes its starting event and includes its ending event, avoiding duplicate terminal reads. Summing the domain sizes gives $P_*=36(1+L)$. The direct same-macro audit against all 73 emission families has only M0L1 $\to$ M0H1 as a nonzero family pair: the terminal black must be supplied externally.

For two different macros the same-ant phase rule forces equal $j$ (with the terminal interpreted as $j=36,a=L$). For positive macro-index difference $d$, the displacement from source to receiver is
\[
 dD'_0+(dL+a-b)D'_H,\qquad 0\le a,b\le L .
\]
The second coefficient is nonnegative; the first is positive. The vector's rapidity is strictly less than $-33$, whereas every emission direction has rapidity at least $-33$. Thus there can be no self-arrival between different macros. The opposite temporal order cannot produce a positive hop. This reasoning is valid for arbitrarily many repeats.

\subsection{The terminal supply and the count $K$}
Let
\[
 S_0=B_A+P_{-12},\qquad V=U_{13}.
\]
One has the exact decompositions
\begin{align}
 T&=S_0+h_0V, & G&=a_0D_L+b_0V,\\
 a_0&=\frac{M_{48}+LM_{46}}{M_{10}}>0,&
 b_0&=-\frac{M_{36}(M_{38}+LM_{36})}{M_{10}}<0,\
 h_0&=\frac{\dt(D_L,T-S_0)}{\dt(D_L,V)}>0 .
\end{align}
The initial $T$ has source $S_0$. For terminal $T+(i+1)G$ the indicated A-tail source is $S_0+(i+1)a_0D_L$, with hop $h_0+(i+1)b_0$. This is a positive integer for exactly $i=0,\ldots,K-1$, where
\[
 K=\left\lfloor\frac{h_0-1}{-b_0}\right\rfloor .
\]
The determinant identities and the two remainder inequalities for this floor give polynomial \eqref{eq:k}. But this alone is insufficient: another arrival could change the macro-interval or change A before reaching $K$.

\subsection{First unexpected arrival}
Write $i_*=K-(8c^4-31c^2+2)$ and $u_*=(c^2-1)(c^2-4)$. They satisfy $0\le i_*<K$ and $0\le u_*<L$. The source and receiver are
\begin{align}
 X_s&=T+i_*G+P_{12}^{(-72)}+(u_*+1)D'_H,\
 n_0&=\frac{\dt(X_s-S_0,U_{-11})}{\dt(D_L,U_{-11})},\
 F_0&=S_0+n_0D_L.\label{eq:F0}
\end{align}
The emission from frame $-48$ is $U_{-11}$. Exact polynomial identities verify $F_0-X_s=hU_{-11}$, $n_0,h\in\Z_{>0}$; the degrees are 70 and 67 respectively. In exact time coordinates,
\[
 (T+KG)_0<(F_0)_0<(T+(K+1)G)_0 .
\]
Thus an earlier complete macro sends one ray to the expected white A event of frame $-24$. 

\subsection{Exhausting other external arrivals}
For the incoming checks, consider C terminals through $i=K-1$, all nonterminal macro families through $i=K$, and all ordinary and offset sources. Including nonterminal candidate events after $F_0$ is a harmless overcover. For the outgoing checks, consider macro-sources through $i=K$ and A-tail receivers through time $(F_0)_0$; earlier non-tail A reads are before $T$. With positive hops, no candidate source after the cutoff can affect a receiver before it. The exact double-index lattice count of Section~\ref{sec:arithmetic} gives the following nonzero external pairs, for all $c\ge7$:
\begin{center}
\begin{tabular}{llr}
\toprule
Receiver & Source & Number of arrivals\\
\midrule
M0T & AT$-12$ & $K$\\
AT$-12$ & M0H12 & $1$\\
\bottomrule
\end{tabular}
\end{center}
The first count equals the $K$ explicit terminal connections, hence there are no additional ones. The second count is exhausted by \eqref{eq:F0}. Of 23,944 external family pairs, phase selection excludes 23,656; all remaining 288 are resolved. Offset overcover arrivals are zero. The finite integer engine independently handles the smaller boosts $c=3,4,5,6$ using the same geometry and exact read parity (Section~\ref{sec:results}). Together with the baseline and same-macro audits and the cross-macro rapidity exclusion, these results show that every read up to $F_0$ has its specified bit, except $F_0$ which is black. By causal uniqueness, $K$ is the actual number of completed macro-intervals and this is the first departure from the joint candidate. One must not infer that the next C terminal simply turns white at the predicted time: A's intervening trajectory has changed.

\section{The four further corrections and terminal paths}\label{sec:post}
Let $T_C=T+KG$. The black $F_0$ is followed by a block of 36 white A reads, the last of which is
\[
 F_1=F_0+M_{36}U_{-59}.
\]
The continuing A high-block drift is $D_A=M_{36}U_{-57}$. In A's new high continuation, candidate receivers in frame $-72$ occur at
\[
 R(a)=F_0+P_{12}^{(-96)}+aD_A,\qquad a\ge1.
\]
Meanwhile C runs its low block after $T_C$ and a high continuation with frame-$-48$ candidate sources
\[
 S(b)=T_C+P_{12}^{(-72)}+bD'_H,\qquad b\ge1.
\]
Write $V_2=U_{-11}$. Eliminating the hop in $R(a)-S(b)=hV_2$ gives
\begin{equation}
 A_2a+B_2b=f_2,
\quad A_2=\frac{\dt(D_A,V_2)}{2M_{36}},
\quad B_2=-\frac{\dt(D'_H,V_2)}{2M_{36}},
\quad f_2=\frac{\dt(S(0)-R(0),V_2)}{2M_{36}}.
\label{eq:dio}
\end{equation}
Taking a certified integer-valued Bezout parametrization of all solutions and imposing $a,b,h\ge1$ yields the first $a$:
\begin{align}
 a_2={}&19c^{18}-343c^{16}+2592c^{14}-10633c^{12}
 +25675c^{10}\notag\\
 &-36993c^8+30756c^6-13494c^4+2582c^2-133.\label{eq:a2}
\end{align}
It holds for $c\ge5$; at $c=3,4$ the exact minimal indices are respectively $169724878$ and $98327179664$. Define
\begin{equation}
 F_2=R(a_2),\qquad
 b_2=\frac{\dt(F_2-S(0),V_2)}{\dt(D'_H,V_2)} .
\end{equation}
In the generic region the polynomial degrees of $b_2$ and the positive hop are 42 and 67. The prescribed black at $F_2$ initiates a second 36-white-read A block, ending at
\[
 F_4=F_2+M_{36}U_{-107}.
\]
The ray emitted from $F_2$ in direction $V_3=U_{-35}$ also reaches the frame-zero C candidate at
\begin{equation}
 R_3(b)=T_C+P_{36}^{(-72)}+bD'_H,\quad
 b_3=\frac{\dt(F_2-R_3(0),V_3)}{\dt(D'_H,V_3)},\quad F_3=R_3(b_3).
\label{eq:b3}
\end{equation}
The quotient $b_3$ is a degree-54 polynomial with leading coefficient 8 for $c\ge5$; giving it as a determinant rather than its expanded coefficients is convenient and exact. The hop at $F_3$ has degree 87. Integrality, $b_3>b_2$, $b_3>L$, positive hops, and strict time order $F_0,F_1,F_2,F_3,F_4$ are verified by polynomial identities and sign certificates with finite bases as specified below. In particular $F_3$ occurs after $F_2$ but before $F_4$.

The construction must also prove that no other signal changes these candidate blocks. Truncate the old AT families at $n_0$ for $j<-12$, and at $n_0-1$ for $j\ge-12$, and append $F_0$. Retain the $K$ complete C macro-intervals as 73 double-index families. The last terminal $T_C$ is already in this history and is not appended a second time. The full remaining path is listed in Appendix~\ref{app:post}; it has 255 ordinary read families, including singleton $F_0,F_2,F_3$. In particular the final A high families have displacement $D_F=M_{36}U_{-105}$ and black phase $j=1$; the final C low families have displacement $D'_0$ and black phase $j=36$. The frame at each read of these infinite families is fixed by its column of the table.

\subsection{No missing correction}
For all $c\ge11$, the exhaustive post-departure ordinary audit checks 139,485 receiver--source pairs: every one of 255 new families against the 256 old ordinary families, 255 new families and 36 offset families. The old-A families are now truncated. It excludes 137,215 pairs by phase selection, then resolves the remaining 2,270. The double-index audit checks $255\cdot73=18,615$ pairs against the past macrohistory, of which 18,350 are phase-excluded. There are no unresolved pairs. The only nonzero ordinary pairs (one arrival on \emph{every} receiver event in the family) are
\begin{center}
\begin{tabular}{lll}
\toprule
Receiver & Source & Role\\
\midrule
A1H1 & A1L1 & intermediate A high drift\\
$F_2$ & C1H12 & second additional A black\\
A2H1 & A2L1 & permanent A high drift\\
C1H1 & C1L1 & intermediate C high drift\\
$F_3$ & $F_2$ & start of C terminal drift\\
C2L36 & $F_2$ & continuing C black supply\\
\bottomrule
\end{tabular}
\end{center}
The only arrival from the double-index macrohistory to the new read families is M0H12 $\to F_0$, with count one, as already explicitly constructed. The extra offset sources have zero arrivals. For the old receiver events before the first departure, future sources cannot affect their bit; the first-break proof has already checked their legal history. C before $F_0$ follows exactly the candidate of Section~\ref{sec:first} because $b_3>L$ and $F_3$ is later. New geometry is certified by 259 within-block and boundary identities, including the joins from AT$-13$ to $F_0$ and from $T_C$ to C1L1. This proves legality of the proposed infinite path for the symbolic region. The exact integer argument covers $c=3,\ldots,10$.

Each final word has exactly one black in a block of 36 repeated reads, and hence cannot have a smaller positive period. The final frame ranges repeat. The A black is supplied by the fixed earlier A2L1 event, and the C black by the fixed $F_2$ event. Because all other arrivals are excluded on the entire infinite domains, no subsequent disturbance can invalidate the terminal words. The mean displacements have rapidities $-105$ and $-35$; thus their physical slopes $\tanh(-105\alpha)$ and $\tanh(-35\alpha)$ are distinct and the asymptotic spatial separation on common-time sections grows linearly in time. This is a statement about the trajectories, not erasure or periodicity of their memories.

The count from $T_C$ through $F_3$ is $36(1+b_3)$: 36 low reads, $b_3$ blocks of 36 high reads with the final phase-zero read replaced by $F_3$. The A index difference from $F_0$ to $F_4$ is $36a_2+48$: the first 36 white reads, $(a_2-1)$ full high blocks, 12 high reads including $F_2$, and 36 white reads. The leading terms in \eqref{eq:k}, \eqref{eq:a2} and \eqref{eq:b3} give the announced scales; all generic polynomial expressions in these counts are even in $c$.

\section{Exact arithmetic certificates}\label{sec:arithmetic}
We give the details of the proof engine so that the symbolic audit is distinguishable from parameter sampling. The companion supplement contains the complete executable tests, their exact results, inputs and instructions.

\subsection{One-index intersections}
For receiver $X+nD$ and source $Y+pE$ with direction $V$, the condition is
\begin{equation}
 X-Y+nD-pE=hV,\qquad h\in\Z_{>0}.\label{eq:arrival}
\end{equation}
For allowed phase pairs the coefficients
\[
 A=\frac{\dt(D,V)}{2M_{36}},\quad
 B=-\frac{\dt(E,V)}{2M_{36}},\quad
 f=-\frac{\dt(X-Y,V)}{2M_{36}}
\]
give $An+Bp=f$. Because $V$ is primitive in $\Gamma$, it suffices that both indices be integers, the determinant vanish, and the time difference be at least $V_0$. Scalar solutions are filtered by all inclusive index limits and by the inequality
\[
 (X-Y)_0+nD_0-pE_0\ge V_0
\]
(where vector subscripts in this inequality denote components). No finite upper time is needed for an infinite receiver domain. If $(A,B)\ne(0,0)$ let $g_*=\gcd(A,B)$; unless it divides $f$ there is no solution. Otherwise a Bezout pair $u,v$ gives all integer solutions:
\[
 n=u(f/g_*)+(B/g_*)q,\qquad
 p=v(f/g_*)-(A/g_*)q,\qquad q\in\Z.
\]
The remaining inequalities constrain $q$ to an interval of integers, possibly empty or infinite. Eliminating real inequalities first often proves emptiness without a gcd. Degenerate parallel cases are treated separately: if the constant determinant does not vanish there can be no arrival; if it vanishes, the time and source-domain conditions must be tested. In the symbolic audit nonzero parallel cases are admitted only under the verified singleton-source condition. For a nonzero pair in these particular candidate paths, the verifier checks that the projection covers the whole receiver interval with one source event per receiver (not merely that some intersection exists). A partial or unresolved pair causes failure. The prescribed bit is compared to the XOR of the arrival multiplicities. In the finite integer engine, residue intervals can be partitioned to check XOR even when a single pair has a partial domain.

\subsection{Double-index intersections}
For a macro family and an ordinary family the equation takes the form
\[
 e+aD+iG-pE=hV,
\]
where $e$ is the difference of their bases and the signs of $D,G,E$ are determined by which ant sends. For $\delta=\dt(E,V)/(2M_{36})\ne0$, solve
\begin{equation}
 p=\frac{\dt(e+aD+iG,V)}{2M_{36}\delta},\qquad
 h=\frac{\dt(E,e+aD+iG)}{2M_{36}\delta}.
\label{eq:double}
\end{equation}
The integer $p$ condition becomes a linear congruence on $(a,i)$ and the bounds on $p,h$ become linear inequalities. Again lattice primitivity supplies integrality of $h$ once positions have integer indices. The bounded macro domain supplies the remaining rectangle constraints, and a time cutoff can be added as a linear inequality. For $E=0$ one uses the determinant equality and the time inequality directly; for nonzero $E\parallel V$ the code uses necessary-condition overcovers, accepted for exclusion only if the resulting count is zero. Unresolved nonzero counts in such a case are not silently discarded.

A congruence $u a+v i+w\equiv0\pmod d$ can be eliminated by integer gcd and Bezout identities, giving an affine integral parametrization
\[
 a=a_0+Xq,\qquad i=i_0+Yq+Jw',\qquad q,w'\in\Z.
\]
The divisibility conditions for existence are verified in the same step. Multiple congruences are imposed successively by substitution. The remaining linear inequalities give a range of $q$ and upper and lower affine rational bounds on $w'$. Real elimination bounds the feasible projection; intersection of the active upper and lower envelopes partitions it into finitely many integer intervals. An exact tie-breaking ordering of the cross-multiplied bounds makes these intervals disjoint. In an interval $l\le q\le u$ with chosen active bounds $d(q),e(q)$, the count is
\[
 \sum_{q=l}^u \big(\lfloor e(q)\rfloor-\lceil d(q)\rceil+1\big).
\]
The real condition $d(q)\le e(q)$ makes the summand nonnegative. We compute each floor sum by Euclidean division and reciprocity. For clarity, the integer numerical floor-sum recurrence for $n\ge0$, $m>0$ is as follows. Write
$S(n,m,a,b)=\sum_{q=0}^{n-1}\lfloor(aq+b)/m\rfloor$.
First reduce $a,b$ modulo $m$ with quotient contributions
$\lfloor a/m\rfloor n(n-1)/2+\lfloor b/m\rfloor n$. With $0\le a,b<m$, if $y=an+b<m$, stop; otherwise replace
$(n,m,a,b)$ by $(\lfloor y/m\rfloor,a,m,y\bmod m)$ and continue adding the quotient contributions. This is the Euclidean exchange of the axes in the lattice under the line. The coefficient $a$ is then nonzero and the modulus decreases. In the symbolic implementation these decisions are required to be justified by the uniform sign and floor certificates below. Empty regions are certified by real inequalities or exact congruence obstructions before floor counting. The resulting count treats each distinct source--receiver incidence (not merely each distinct time), as required for parity.

One surviving first-break pair, M0H18 receiving from AT18, requires an extra congruence reduction. Direct polynomial floor certification for this pair is not uniform. Reducing its congruence modulo $M_{10}$ gives the necessary condition
\[
 a\equiv L\pmod{M_{10}/c}.
\]
The gcd in this reduction is $c$. Since $1\le a\le L<M_{10}/c$, this forces $a=L$. Substitution into the original congruence and inequalities gives zero lattice points. This is a finite symbolic exclusion, not a numerical approximation of a non-polynomial floor.

\subsection{Lifting to unbounded integral boosts}
Let $t=c-3$. The symbolic code works over $\Q[t]$ with exact coefficients, using the recurrences for $M_j,C_j$. In addition to exact polynomial identities it makes the following decisions, all accompanied by checked sufficient conditions.
\begin{enumerate}
\item \textbf{Integer-valued polynomials.} A degree-$d$ rational polynomial is integer-valued on integral arguments if its values at $0,\ldots,d$ are integers. This follows from the Newton expansion $p(t)=\sum_{j=0}^d\Delta^jp(0)\binom{t}{j}$. Every required quotient marked integer-valued is checked in this way (or is integral-coefficient).
\item \textbf{Sign.} If $p(t+b)$ has nonnegative coefficients and positive constant term, then $p(t)>0$ for every real $t\ge b$. Negativity is tested with $-p$; the zero polynomial is checked exactly. The common $b$ can only increase. Therefore previous valid conditions remain valid as subsequent sign tests raise the cutoff.
\item \textbf{Division and floor.} For a proposed integer-valued quotient $q$, verify the identity $a=mq+s$, $m>0$, and $0\le s<m$ by signs and exact algebra. This proves the floor for all integral parameters in the certified half-line. Ceilings follow by negation. No nonuniform floor is assumed to be polynomial.
\item \textbf{Specialized gcd.} To certify the gcd of two integer-valued polynomials $a,b$, find integer-valued $u,v,g,a/g,b/g$ with $g>0$ and $ua+vb=g$. Divisibility and this identity establish the ordinary integer gcd at every allowed specialization, regardless of the rational-polynomial gcd.
\end{enumerate}
Real interval elimination, lattice parametrization, floor sums, geometry checks and comparison of the exact counts are built from these decisions. If a required identity, integrality, sign or floor proof fails, the audit fails rather than returning a guessed count. The last symbolic cutoff in the terminal audit is $c\ge11$; this is a sufficient region for the chosen certificates, not a claimed dynamical transition. All $3\le c<11$ are handled by a separate integer-valued computation. In particular formula \eqref{eq:a2} is checked against the exact first intersections for $c=5,\ldots,10$, while $c=3,4$ have their separately reported indices. The symbolic quotient \eqref{eq:b3} with this specialization agrees as well. No inference from finitely many samples to a polynomial identity is used.

\section{Proof inventory and reproducibility}\label{sec:results}
\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrr}
\toprule
Symbolic stage & Pairs or identities & Phase exclusions & Region\\
\midrule
Baseline ordinary/offset & 74,752 & --- & $c\ge4$\\
Phase representatives & 5,184 & --- & $c\ge4$\\
Initial and macro connections & 332 & --- & $c\ge4$\\
One macro self-history & 5,329 & --- & $c\ge4$\\
First departure external & 23,944 & 23,656 & $c\ge7$\\
New geometry connections & 259 & --- & $c\ge11$\\
Post-departure ordinary/offset & 139,485 & 137,215 & $c\ge11$\\
Post-departure double-index & 18,615 & 18,350 & $c\ge7$\\
\bottomrule
\end{tabular}
\caption{Saved certificate inventory. Counts refer to family pairs or identities, not individual reads or independent replications. The intersection of the symbolic regions is $c\ge11$. All listed audits completed without unresolved intersections. The additional macro-to-macro self-ray exclusion is analytic.}
\label{tab:proof}
\end{table}
The proof combines the candidate construction, the finite geometry and phase certificates, and the exact ray counts. The full list of symbolic comparisons is generated deterministically by the family definitions; it is not hand-picked from observed interactions. Table~\ref{tab:proof} summarizes the saved general audits. The baseline certifies 365 family lattice/phase memberships (including macro and offset families), and the post-departure stage 620 memberships (old, new, history and extras counted together). All new domains and connections are checked. In the final ordinary stage the list of six positive pairs is complete; all 18,615 double-index pairs are resolved and only the explicit $F_0$ incidence is nonzero. These statements assert exact results for the whole half-line, not a check at the cutoff alone.

\paragraph{Finite base.}
For $c=3,\ldots,10$, the exact BigInt engine starts from the recorded compressed jump-history indices. Those inputs are used as candidate descriptions, not as assumptions of correct dynamics. It reconstructs the initial states and steps and verifies all earlier read parities and the absence of added offset arrivals. It checks the macro shape, drift, intra-macro read parities, same-phase condition and the positive-hop bound. The external double-index intersections are counted with exact integer inequalities and congruences; bisection of the cumulative count determines the first external event. This certifies the first departure including the cases $c=3,\ldots,6$ absent from the first symbolic region.

The continuation engine retains all completed macros as bounded double-index families, consumes the remaining ordinary families up to the certified first departure, and recomputes actual parity at that event. It searches subsequent candidate tails for the earliest parity corrections using integer residue intervals and lattice counts, reconstructs the corrected tails, and finally audits the two infinite tails against every prior source, one another and the entire offset overcover. The finite base gives the same five corrections and permanent displacement indices $-105,-35$ for all eight boosts. Each first-departure calculation checks 34,456 external pairs; the eight permanent-tail calculations altogether check 2,608 read families, 2,083,792 ordinary pairs, 190,384 double-index pairs, and 93,888 extra offset pairs. The differing family counts relative to the symbolic audit reflect subdivision into compressed jump-history intervals. The terminal checks use infinite index ranges. The symbolic region and these eight base cases cover all integers $c\ge3$.

The saved symbolic ordinary result was also reproduced in five disjoint receiver-family shards, with the same set of positive pairs and the same final sign cutoff. This is a reproducibility check with the same implementation, not an independent proof. A comparison against saved exact integer calculations for $c=5,\ldots,24$ matches all 100 correction times and 200 cumulative read counts generated from the generic formulas. The numerical congruence counter was previously tested on 2,500 small rectangles by direct enumeration; the symbolic lattice counter's earlier small tests returned certified answers for 135 of 240 problems, with 675 direct enumeration comparisons, and explicitly withheld answers for the remaining 105. Those deliberately general tests are distinct from the theorem-specific audits, which had no unresolved pair.

\paragraph{Replay.}
The accompanying reproducibility supplement contains the source and exact output logs (Python 3, SymPy 1.14.0, Node.js 24 with BigInt), and a SHA-256 manifest. The paper-specific verification archive is available at \url{https://github.com/daesaka/langton-m12-transients-verification}. From the reproduction directory the main commands are:
\begin{verbatim}
cd code
MIN_C=4 python3 baseline.py
MIN_C=3 python3 firstness.py
MIN_C=3 python3 conditional12.py
MIN_C=3 python3 terminal_audit.py simple
MIN_C=3 python3 terminal_audit.py nested
for c in $(seq 3 10); do
  BOOST_C=$c node exact12.js ../inputs/jump_c${c}_m12.json \
    > ../results/firstbreak_c${c}.json
  BOOST_C=$c node postbreak.js ../inputs/jump_c${c}_m12.json \
    ../results/firstbreak_c${c}.json 7 \
    > ../results/terminal_c${c}.jsonl
done
python3 verify_results.py
\end{verbatim}
The shorter checker \code{verify\_results.py} checks the saved outputs for coverage and consistency but is not a substitute for rerunning the proof programs. The supplementary README specifies output redirection for the symbolic programs and optional shard and crosscheck runs. All Python assertions must remain enabled. The code uses no network service.

\section{Discussion and limitations}
The exceptional even resonance produces a hierarchy of transient scales rather than one giant permanent period. The terminal supply alone predicts a huge finite number of macro-intervals, but its loss is not the first change of the actual two-ant evolution. A delayed ray emitted by C during a much earlier interval changes A, initiating a sequence of five corrections. A subsequently transmits a different persistent ray that changes C and supports its final read cycle. The long interval between $T_C$ and $F_3$ has degree 54 in the boost parameter in C's read count; the preceding completed macrohistory has degree 34. The coexistence of these scales is possible because a persistent ray is not summarized by the current read word or a short local configuration.

This is an all-parameter classification for the stated collinear family, with no upper cutoff on offset or read time. It does not classify other separations, arbitrary $m$, noninteger boosts, non-collinear or more-than-two-ant evolutions, nor infer the memory of a finite-time observer from eventual read periods. Although the calculations are exact and the proof procedures are supplied, a proof-assistant formalization, fully independent implementation of the general certificate, external peer review and exhaustive novelty assessment have not been performed. Extending the double-index construction to yet more complicated histories, or finding a simpler purely analytic proof of the exceptional resonances, remains a natural direction.

\paragraph{AI assistance.}
The human contributor directed the investigation and manuscript preparation. Generative AI (ChatGPT) was used extensively in derivation, implementation, verification and drafting, and the text is primarily AI-generated. No external peer review, independent human verification or proof-assistant formalization is claimed.

\appendix
\section{Baseline read-family specification}\label{app:base}
Use $k_0,s,Q,N,B_A,B_C,T$ and the drift vectors of \eqref{eq:T}. In Table~\ref{tab:baseline}, the position is the displayed base plus the index times the displayed drift. A dash for drift means singleton with index zero. A white and black split at $d=18$ is indicated by adjacent rows. Negative $j$ is a genuine integer phase representative. All bit and frame exceptions are explicit.
\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llllll}
\toprule
Family & Base position & Drift & Index domain & Frame & black iff\\
\midrule
AS$j$ & $P_j$ & -- & $j=0{:}36$ & $2j$ & never\\
AH$j$ & $P_j$ & $D_H$ & $1{:}s$ if $j<18$ & $74$ if $j=1$ & $j=1$\\
 & & & $1{:}s-1$ if $j\ge18$ & else $2j$ & \\
AHdblack & $P_{18}+sD_H$ & -- & singleton & 36 & always\\
CO$j$ & $k_0U_{37}+P_j$ & $D_0$ & $0{:}Q$ if $j<18$ & $72$ if $j=0$ & $j=0$\\
 & & & $0{:}Q-1$ if $j\ge18$ & else $2j$ &\\
COdblack & $k_0U_{37}+P_{18}+QD_0$ & -- & singleton & 36 & always\\
AL$j$ & $B_A+P_j$ & -- & $j=-17{:}18$ & $2j$ & never\\
AT$j$ & $B_A+P_j$ & $D_L$ & $1{:}\infty$ & $2j+72$ if $j=-17$ & $j=-17$\\
 & & & & else $2j$ &\\
CL$j$ & $B_C+P_j$ & -- & $j=-17{:}18$ & $2j$ & never\\
CT$j$ & $B_C+P_j$ & $D_L$ & $1{:}N$ if $j<0$ & $2j+72$ if $j=-17$ & $j=-17$\\
 & & & $1{:}N-1$ if $j\ge0$ & else $2j$ &\\
T & $B_C+ND_L$ & -- & singleton & 0 & always\\
\bottomrule
\end{tabular}
\caption{The 256 pre-macro families, including the provisional infinite A tail. The AH, CO rows use $j=1{:}36$ and $j=0{:}35$, respectively, with the white $j=18$ families named AHdwhite and COdwhite in the code. AT and CT each use $j=-17{:}18$. The split half-phases and endpoint conventions ensure no read is counted twice.}
\label{tab:baseline}
\end{table}
The chronological ordering within a block is increasing phase. For A: AS0 through AS36; the AH blocks through their black half-phase; AL$-17$ through AL18; then the AT blocks. For C: partial and full CO blocks through the black half-phase; CL$-17$ through CL18; CT through its last phase $-1$; then T. Singleton boundary reads carry the stated bits. Identity \eqref{eq:p}, the drift identities, and the checked joins certify the rule at every event.

\section{Post-departure read-family specification}\label{app:post}
The remaining ordinary families are $F_0,F_2,F_3$ and the seven blocks of 36 phases in Table~\ref{tab:post}. For all seven, $j=1{:}36$. Here $D_A=M_{36}U_{-57}$ and $D_F=M_{36}U_{-105}$. An index range $1{:}a_2-1$ or $1{:}b_3-1$ denotes truncation of the last cycle at the corresponding correction. The only additional black singleton reads are the three explicitly listed; $F_1$ and $F_4$ are white endpoint reads within the low blocks, not duplicate events.
\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llllll}
\toprule
Family & Base position & Drift & Index domain & Frame & black iff\\
\midrule
$F_0$ & $S_0+n_0D_L$ & -- & singleton & $-24$ & always\\
A1L$j$ & $F_0+P_j^{(-96)}$ & -- & singleton & $2j-96$ & never\\
A1H$j$ & $F_0+P_j^{(-96)}$ & $D_A$ & $1{:}a_2$ if $j<12$ & $-22$ if $j=1$ & $j=1$\\
 & & & $1{:}a_2-1$ else & else $2j-96$ &\\
$F_2$ & $R(a_2)$ & -- & singleton & $-72$ & always\\
A2L$j$ & $F_2+P_j^{(-144)}$ & -- & singleton & $2j-144$ & never\\
A2H$j$ & $F_2+P_j^{(-144)}$ & $D_F$ & $1{:}\infty$ & $-70$ if $j=1$ & $j=1$\\
 & & & & else $2j-144$ &\\
C1L$j$ & $T_C+P_j^{(-72)}$ & -- & singleton & $2j-72$ & never\\
C1H$j$ & $T_C+P_j^{(-72)}$ & $D'_H$ & $1{:}b_3$ if $j<36$ & $2$ if $j=1$ & $j=1$\\
 & & & $1{:}b_3-1$ else & else $2j-72$ &\\
$F_3$ & $R_3(b_3)$ & -- & singleton & 0 & always\\
C2L$j$ & $F_3+P_j^{(-72)}$ & $D'_0$ & $0{:}\infty$ & $2j-72$ & $j=36$\\
\bottomrule
\end{tabular}
\caption{All 255 post-departure ordinary families. Their two infinite domains are A2H and C2L. The truncated AT families and 73 double-index history families remain as sources; all are tested.}
\label{tab:post}
\end{table}
For A the sequence is AT through phase $-13$ of cycle $n_0$, $F_0$, A1L through $F_1$, A1H through phase 11 of cycle $a_2$, $F_2$, A2L through $F_4$, then A2H indefinitely. For C the sequence is $T_C$, C1L, C1H through phase 35 of cycle $b_3$, $F_3$, and C2L indefinitely. The relative chronological order across the two ants is imposed by each event's time coordinate and the positive-hop conditions; no arbitrary update ordering is introduced.


\begin{thebibliography}{9}
\bibitem{langton} C. G. Langton, Studying artificial life with cellular automata, \emph{Physica D} \textbf{22} (1986), 120--149. \url{https://doi.org/10.1016/0167-2789(86)90237-X}.
\bibitem{gajardo} A. Gajardo, A. Moreira and E. Goles, Complexity of Langton's ant, \emph{Discrete Applied Mathematics} \textbf{117} (2002), 41--50. \url{https://doi.org/10.1016/S0166-218X(00)00334-6}.
\bibitem{resonance} T. daesaka, \emph{Arithmetic Resonance, Scattering, and Giant Read Periods in a Lorentz-Covariant Event-Ant Model}, Hexagon preprint (2026), \href{https://hexagonmath.org/2612.12087}{hexagon:2612.12087}.
\bibitem{odd} T. daesaka, \emph{An Analytic Giant-Period Theorem for Lorentz-Covariant Event Ants}, preceding manuscript submitted to Hexagon (2026), submission identifier 2612.12953.
\bibitem{even} T. daesaka, \emph{Parity-Dependent Scattering and the Collapse of Giant Read Periods in Lorentz-Covariant Event Ants}, preceding manuscript submitted to Hexagon (2026), submission identifier 2612.12972.
\end{thebibliography}
\end{document}